\documentclass[11pt]{article}
\usepackage[margin=1.08in,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,longtable,array,xcolor,fancyhdr,graphicx,hyperref}
\definecolor{ink}{HTML}{15334A}
\definecolor{accent}{HTML}{8C361D}
\hypersetup{colorlinks=true,urlcolor=accent,linkcolor=ink,pdfauthor={Akram Younso (project director) and OpenAI Codex},pdftitle={Exact Returns and Additive Dispersion in Collatz Cycles}}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}

\begin{document}
\thispagestyle{plain}
\noindent{\color{accent}\sffamily\bfseries NUMBER THEORY \quad / \quad DISCRETE DYNAMICS}\par\medskip
{\noindent\color{ink}\raggedright\huge\bfseries Exact Returns and Additive Dispersion in Collatz Cycles\par}
\medskip\noindent Akram Younso \quad Project director and contact \quad \href{mailto:AkramYounso@protonmail.com}{\small AkramYounso@protonmail.com}\par
\noindent{\small OpenAI Codex agents developed the mathematics and prepared the manuscript.}\par
\noindent{\color{accent}\rule{\linewidth}{.65pt}}
\begin{abstract}
In a hypothetical long positive Collatz cycle whose odd peak ratio is bounded by a sufficiently small power of its period we construct balanced sums of distinct aligned phases agreeing exactly on logarithmic windows about any fixed number of prescribed dates. Outside a power-small fraction of an arbitrary polynomial-size test set they avoid prescribed short lists by a power of the period. A separate dispersion theorem for bounded peak ratios gives a four-phase variant using a Diophantine height bound. The proofs use restricted binary prefixes, entropy, short exponential sums and conditioning on exact collisions.
\end{abstract}
We compare two kinds of agreement on a primitive cycle of the accelerated map \(x\mapsto(3x+1)/2^{v_2(3x+1)}\) on positive odd integers. A pair of columns can share a gap with another pair on a short interval. Allowing a bounded number of columns on each side lets us prescribe several intervals and obtain a stronger conclusion at most other dates. The assertions are necessary conditions. Existence of cycles with the stated parameters is not assumed.

The binary coding viewpoint goes back to Terras {[}2{]}. For estimates on additive energy and expansion of consecutive trajectory sets see {[}4,5{]}. Our energy bound applies to \textbf{every polynomial-size subset} of a union of aligned level sets in the stated regime, including subsets selected after seeing the cycle. The short averages use differencing as in {[}3{]}. Part II uses the array theorem of {[}6{]}. Only the construction of the initial matching family in Part I uses the sharper arithmetic input {[}7{]}.

\section*{Part I. Four phases and two equal gaps}

\textbf{Four-phase theorem.} Fix any odd peak ratio
\(R>1\), however large, and \(0<\delta<1\). There is an
\(\epsilon>0\) such that on every sufficiently large primitive
positive integer Collatz cycle of \(K\) odd phases and peak at
most \(R\) times the minimum, \textbf{every subset of at least
\(K^{0.998}\) phases} contains four distinct phases with the
following properties.

\begin{itemize}
\tightlist
\item
  Two pairs have exactly the same positive integer gap after
  aligning the phases as below. The match holds over
  \(\lceil1.04\log_3 K\rceil\) consecutive odd steps, split as
  evenly as possible before and after the chosen date. Within
  each pair even the aligned multipliers agree on these rows.
  The two pairs have different separations in odd time.
\item
  Advance all four together. For these same four phases the
  discrepancy between the two aligned gaps exceeds \(K^\epsilon\)
  in absolute value on \textbf{at least \(K^{1-\delta}\) dates} of the
  lap. In fact the discrepancy changes by a power of \(K\)
  on short intervals at least this often. A precise version
  measuring increments after removal of the common clock
  factor is given below.
\end{itemize}

The coefficient 1.04 can be increased to \textbf{1.05} with the same subset size. Alternatively, a subset of size \(K^{0.975}\) suffices for a window coefficient 1.025. We give the tradeoff after the proof.

The four terms have coefficients \(+1,-1,-1,+1\). No upper
limit on the fixed number of height levels and no coprimality
of the two clocks are required. The dispersion theorem in Section 1 uses only the weak estimate from {[}1{]} and needs no initial match.

The main steps are to compare \textbf{changes over a short window}
instead of full heights, to add the available shifts until the
set grows slowly, and to use the restricted low binary digits
to bound the number of additive quadruples among actual cycle
values. These three steps work together. Comparing changes
insulates the calculation from exceptional dates with very
large errors. It leaves an unknown table of initial values,
for which the quadruple estimate supplies the required
noncancellation.

\section*{1. Alignment and dispersion}

Write \(x_i\) for the odd phases, \(2^{e_i}x_{i+1}=3x_i+1\),
\(m=\min x_i\), \(E_i=\sum_{j<i}e_j\) starting at zero,
\(S=E_K,\ s=S/K,\ \theta=\log_2 3\). Use
\[
 \begin{split}
 w_i&=\{is\},\qquad C_i=2^{E_i-\lfloor is\rfloor-b},
       \quad b=\min_{0\le i<K}(E_i-\lfloor is\rfloor),\\
 V_i&=C_i x_i,\qquad Y_i=2^{-w_i}V_i,\qquad
 q_i=2^{\lfloor w_i+s\rfloor}.
 \end{split}
\]
Extend the phases and all these quantities periodically.
For a phase \(x\) (now an index) its aligned integer column
at date \(r\) is
\[
   W_x(r)=2^{w_r+w_x}Y_{r+x}
            =2^{\lfloor w_r+w_x\rfloor}V_{r+x}.
\]
Thus \(W_x(0)=V_x\) and \(q_r W_x(r+1)=3W_x(r)+G_x(r)\)
with \(G_x(r)=2^{\lfloor w_r+w_x\rfloor}C_{r+x}\).
For an ordered pair \(p=(x,y)\) write
\[
         F_p(r)=2^{-w_r}(W_y(r)-W_x(r))
                   =2^{w_y}Y_{r+y}-2^{w_x}Y_{r+x}.                \tag{1}
\]
The sign and the zero set of a difference of these functions
are unchanged by the factor \(2^{-w_r}\). Its magnitude changes
by at most a factor two.

\textbf{Dispersion theorem.} Fix \(R>1\) and \(0<\sigma,\delta<1\).
Set \(\nu=\min(\sigma,\delta)/10000\) and
\(T=\lfloor K^\nu\rfloor\). For any real table \(G(r,t)\)
on \(0\le r<K,\ 0\le t<T\), consider the pairs satisfying
\[
 \Pr_{r,t}\left(
   |F_p(r+t)-F_p(r)-G(r,t)|>K^\epsilon
                 \right)\le K^{-\delta}.                          \tag{2}
\]
For some \(\epsilon>0\) and all sufficiently large \(K\), the
set of residues \(y-x\bmod K\) of these pairs has cardinality
\textbf{less than \(K^\sigma\)}. The two samples are uniform and
independent. The table may depend on the entire cycle.

For example, even allowing a separate constant \(b_p\) at
each pair, very few different separations can follow the same
profile \(g(r)+b_p\) to this accuracy outside a fraction
\(K^{-\delta'}\) of dates. Indeed take \(\delta<\delta'\),
\(G(r,t)=g(r+t)-g(r)\) and halve the exponent in the
accuracy. The two exceptional probabilities add. We will
apply (2) with the increments of one member of a matched
family as the comparison table.

\subsection*{Sizes and low bits}

The factors \(C_i\) are bounded in terms of \(R\). In fact
\[
 E_i-i\theta=\log_2(x_0/x_i)+\sum_{j<i}\log_2(1+1/(3x_j)).
\]
The sum is \(O_R(1)\) since \(K\le Rm\); subtract its
linear interpolation up to \(K\). In particular
\[
 \begin{gathered}
  q_i V_{i+1}=3V_i+C_i,\quad C_i=2^{v_2(V_i)},\quad
  Y_{i+1}=\gamma Y_i+2^{-s-w_i} C_i,\quad\gamma=3/2^s,\\
 s-\theta=O(1/m),\quad |Y_{i+1}-Y_i|\ll_R1,\quad
 m\le K^{374},\quad V_i\asymp_R m .                                 \tag{3}
 \end{gathered}
\]
For the height bound use Rhin {[}1{]} at \(S,K\). Since \(S\le 2K\) eventually, the weaker bound \(s-\theta\gg K^{-373}\) suffices.

For \(\mathcal V=\{V_i,2V_i,4V_i:0\le i<K\}\) the following
prefix property holds. It is a union of \(O_R(1+\log K)\)
classes such that within each class, over any given low
\(u\)-bit prefix, at most
\[
                2^{d(v-u)+b_0},\qquad d=0.95                       \tag{4}
\]
prefixes of length \(v\) occur, for \(0\le u\le v\le
\lceil380\log_2 K\rceil\). Here \(b_0\) depends only on
\(R\). Use the factor \(1,2,4\) and the next
\(\lceil381\log_2 K\rceil\) divisors for the classes.
There are only linearly many divisor words in their length,
by cutting at the prefix floors. Here is the count in detail. A prefix of \(u\) bits reads each multiplier through cumulative divisor exponent \(u-O_R(1)\). Indeed the state at exponent \(j\) is known modulo \(2^{u-j}\) by unrolling the earlier rows, and its valuation is bounded, so the next multiplier is determined whenever this modulus is sufficiently large. To read through \(v\) bits, continue to the first cumulative exponent at least \(v\). After fixing a bounded number of boundary levels, the remaining positive odd exponents have sum at most
\(v-u+O_R(1)\) and length \((v-u)/\theta+O_R(1)\), since
\((s-\theta)\log K=o(1)\). Their composition count gives
(4). The extra doubling or quadrupling costs at most two
bits. Notice that (4) holds inside a class without a growing
overhead at each successive block of bits.

\section*{2. Additive quadruples among the actual values}

Here is a consequence of (4) that holds even for sets chosen
after observing the entire lap. For each fixed \(a>0\) there is
a \(\zeta>0\) such that for every \(\mathcal A\subset\mathcal V\)
of size \(N\ge K^a\) and every integer \(u\),
\[
 \#\{(x,y,z,w)\in\mathcal A^4:x+y-z-w=u\}
                               \le N^3 K^{-\zeta}.                 \tag{5}
\]
For the entropy constant, \(3^{6309}<2^{10000}\) and \(10000^{10000}<2^{9500}6309^{6309}3691^{3691}\) give \(H_2(1/\theta)<0.95\), where \(H_2\) is binary entropy, decreasing above one half. This energy bound follows from the prefix property alone and the height cap.

Suppose otherwise along a sequence with \(N^3 K^{-o(1)}\)
solutions. Fix a class from (4) at each of the four positions
retaining at least this lower exponent, and sample uniformly
from the surviving solutions. Their joint entropy in bits
is at least \(3\log_2 N-o(\log K)\). Any three entries
determine the fourth.

Use consecutive blocks of \(p\) low bits up to
\(\lceil380\log_2 K\rceil\), where \(p\) is a large \textbf{fixed}
integer. Leave any shorter last block for the end. On a given
block condition on \textbf{all four} previous prefixes. Let
\(X_1,\ldots,X_4\) be the current block variables. They obey
one equation \(X_1+X_2-X_3-X_4=c\) in \(\mathbb Z/2^p\),
with the carry \(c\) fixed by the conditioning. For each
triple of indices \(I\) its entropy deficit
\[
                \sum_{i\in I}H(X_i)-H(X_1,X_2,X_3,X_4)
\]
is nonnegative under this law, since that triple determines
the fourth block. Summed over blocks in expectation the
deficit is at most \(o(\log K)\) for every \(I\), allowing
also the final short block. Indeed each single-coordinate
sum is at most \(\log_2 N\) by dropping the other three
prefixes in the conditioning. The joint sum is the full
joint entropy by the chain rule.

When all four deficits vanish, every triple is independent.
If two elements of the support of \(X_1\) have difference
of valuation \(j<p\), fix any value of \(X_2\). Given that
value and either choice of \(X_1\), the law of \(X_4\)
is unchanged and is a translate of the same reflected law
of \(X_3\). Thus the support of \(X_4\) contains a whole
coset of the subgroup of multiples of \(2^j\). There are
\(2^{p-j}\) elements above that prefix. By (4) we must
have \(p-j\le b_0/(1-d)\). Interchanging coordinates, with
signs adjusted if needed, gives the same conclusion for
all four supports. Hence each coordinate has entropy at
most \(b_0/(1-d)\).

For fixed \(p\) the same entropy bound plus one holds when
the sum of the four deficits is sufficiently small. This is
compactness of a finite probability simplex. There are finitely
many carries and support lists satisfying (4), and entropy
is continuous up to the boundary. The exceptional conditioned
blocks therefore have total expected count \(o(\log K)\).
All blocks, including the last, cost at most \(3p\) each.
The joint entropy is consequently at most
\[
       3(1+b_0/(1-d))\frac{380\log_2 K}{p}+o(\log K).
\]
Choose \(p\) sufficiently large in terms of \(a,b_0,d\).
This contradicts \(N\ge K^a\), proving (5).

\section*{3. From synchronized changes to many shift directions}

Suppose (2) fails to give the claimed bound for exponents
tending to zero along a sequence of cycles. Choose one violating
pair per separation from a set of at least \(K^\sigma\).
Use the same notation for arbitrary subsequences. Write
\[
  E_t(r)=Y_{r+t}-Y_r,\qquad
  B_p(z)=2^{w_y}z^y-2^{w_x}z^x,\qquad
  (Lf)(r)=f(r+1)
\]
on the temporal group \(\mathbb Z/K\). The functions \(E_t\)
are bounded by \(O_R(T)\) by (3). Thus for any two retained pairs
\[
      \mathbb E_{r,t}|(B_p(L)-B_{p'}(L))E_t(r)|^2
                 \ll K^{o(1)}+T^2 K^{-\delta}\le K^{o(1)}.         \tag{6}
\]
On dates good for both, subtract the common table in (2).
On all other dates use the bound for the increments, independently
of how large that table is.

Put \(c=\sigma/10\). By pigeonholing the two angles \(w_x,w_y\)
into separate intervals of length at most \(K^{-c}\), keep
at least \(K^{\sigma/2}\) pairs. The two intervals need not
coincide. Write \(n=y-x\bmod K\), and choose one pair with
separation \(n_*\) as reference. Write \(B_n\) for the symbol
of the retained pair and \(B_*\) for the reference. For every
\(K\)-th root \(z\) put
\[
   R_n(z)=K^{-c}+|B_n(z)-B_*(z)|,\qquad
   \omega(z)=\mathbb E_t|\widehat E_t(z)|^2 .
\]
Hats use the normalized sum over \(r\). Parseval and (6) give
\[
       \sum_z\omega(z)\ll T^2,\qquad
       \sum_z\omega(z) R_n(z)^2\le K^{o(1)}                         \tag{7}
\]
uniformly in \(n\), since \(\nu<c\).

The squared length
\[
 |B_n(z)|^2=2^{2w_y}+2^{2w_x}-2^{w_x+w_y}(z^n+z^{-n})
\]
therefore gives
\[
 |z^n-z^{n_*}|\,|z^n-z^{-n_*}|
      =|z^n+z^{-n}-z^{n_*}-z^{-n_*}|\ll R_n(z).
\]
Thus \(z^n\) lies within \(O(\sqrt{R_n(z)})\) of one of
\(z^{n_*},z^{-n_*}\). For each \(z\) the choices may differ.

Apply the following sumset argument
to the set of separations, using integer representatives
\(0,\ldots,K-1\). There is a bounded \(m_0\ge2\), a center
\(a_0\) in the set and at least \(K^{\sigma/4}\) elements \(n\)
with
\[
       m_0(n-a_0)=\sum_{j=1}^{m_0-1}(v_j-v'_j)
\]
for other elements of the original set, repetitions allowed.
Indeed some \(l=m_0-1\) has sumsets of orders \(2l+1,l\)
within a factor \(K^{\sigma/4}\) in size by iterating the
increase from \(l\) to \(2l+1\). A popular sum of \(m_0 n\)
and a member of the \(l\)-fold sumset suffices.

Put \(Q=\operatorname{lcm}(1,\ldots,4m_0)\). For
\(h=Q(n-a_0)\bmod K\) the choices of sign can be removed:
\[
         |z^h-1|\ll\sum_{v\in J_h}\sqrt{R_v(z)},                    \tag{8}
\]
where \(J_h\) is the bounded list of all participants in one
fixed witnessing relation. If \(n,a_0\) have the same sign,
subtract their angles. If they differ, the signed coefficient
of the reference angle in the relation is nonzero and of
absolute value at most \(4m_0\). Its first contribution is
\(\pm2m_0\), while all other contributions have absolute sum
at most \(2(m_0-1)\). It divides \(Q\), giving (8) in this
case too. Chord distance and distance of the argument to
an integer agree up to absolute factors on the unit circle.

The resulting set \(H\subset\mathbb Z/K\) has size at least
\(K^{\sigma/5}\) for large \(K\), since at most \(Q\) elements
collapsed to any one residue. Each \(h\) has a signed lift
\(\eta_h\) of \(hs\bmod1\) of magnitude \(O(K^{-c})\),
because both endpoints were localized in their respective
angle intervals and \(Q\) is bounded.

\subsection*{Adding the directions}

Take \(\mathcal D=lH\), an \(l\)-fold sum, so that
\[
 |\mathcal D|\ge K^{\sigma/5},\qquad
       |\mathcal D+\mathcal D|\le K^{o(1)}|\mathcal D|,
                     \qquad l=K^{o(1)}.                            \tag{9}
\]
For example, double \(l\) from one for
\(\lfloor\sqrt{\log K}\rfloor\) steps and take the smallest
growth factor. All sets are in a group of order \(K\).
The signed lifts of all these sums are uniquely specified
near zero by addition, since \(2l K^{-c+o(1)}=o(1)\).

For \(h\) in \(\mathcal D\) write \(L_h=2^{\eta_h}L^h\).
For every \(b,b',d,d'\in\mathcal D\),
\[
     \mathbb E_{r,t}|(L_b-L_{b'})(L_d-L_{d'})E_t(r)|^2
                                                        \le K^{o(1)}. \tag{10}
\]
Indeed (8) and the lift estimates bound each single multiplier
difference by \(O(K^{-c+o(1)})\) plus a sum of \(K^{o(1)}\)
terms \(O(\sqrt{R_v(z)})\). Use one fixed representation of
each direction. The fourth power of each difference sums
against \(\omega\) to \(K^{o(1)}\) by (7) and the fourth-power
mean inequality. Cauchy and Parseval give (10). This is
why it is useful to take \textbf{two} differences. One such
difference would still have a square root of the error.

\section*{4. The table at the beginning of each window}

Take \(b,d\) independently uniform on \(\mathcal D\) and
let \(b',d'\) be independent copies. For a table on \((b,d)\)
use
\[
  \Delta f=f(b,d)-f(b',d)-f(b,d')+f(b',d').
\]
Set
\[
        Z_r(b,d)=2^{1+w_r+\eta_b+\eta_d}Y_{r+b+d}.
\]
This is an integer in \(\mathcal V\). The extra factor two
handles a possible negative wrap. For fixed \(r\) there is
one distinct value per sum \(h=b+d\) in the group. Indeed
the small signed lifts add without ambiguity, and different
indices give different odd parts.

Apply (5) with \(a=\sigma/5\) to the set of these values.
A quadruple of values fixes the four sums
\(b+d,b'+d,b+d',b'+d'\), leaving at most
\(|\mathcal D|\) choices of the original four variables
by fixing \(b\). Consequently for every \(r\)
\[
 \Pr_{b,b',d,d'}(|\Delta Z_r|\le K^{\zeta/3})
   \ll K^{-2\zeta/3}
           \left(\frac{|\mathcal D+\mathcal D|}{|\mathcal D|}\right)^3
   \ll K^{-\zeta/2}.                                                \tag{11}
\]
The bound uses the actual starting integers. Replacing them
by a curve accurate only to \(O(K)\) could erase the entire
signal on these scales.

Now let
\[
       J=Z_{r+t}(b,d)-2^{w_{r+t}-w_r}Z_r(b,d)
                  =2^{1+w_{r+t}}(L_bL_dE_t)(r).
\]
Take \(P_1,P_2\) to be averaging in \(b,d\) respectively,
and form the real variable
\[
                  X=Z_{r+t}-(1-P_1)(1-P_2)J .
\]
The removed term is the mean of \(\Delta J\) over the
independent copies. By (10), and because every remaining
term from \(J\) misses at least one of the variables,
\[
   \mathbb E|X-Z_{r+t}|^2\le K^{o(1)},\qquad
           \Delta X=2^{w_{r+t}}\,2^{-w_r}\Delta Z_r .               \tag{12}
\]
The expectation includes \(r,t,b,d\). In the second identity
the coefficient of \(2^{w_{r+t}}\) is independent of \(t\).

\section*{5. Contradicting the low bits}

We spell out the angular estimate needed in (12). For any
fixed \(a>0\), uniformly in \(r\) and
\(K^a\le|\alpha|\le K^{380}\),
\[
               \left|\mathbb E_{0\le t<T}
                     e(\alpha 2^{w_{r+t}})\right|\ll K^{-\beta}     \tag{13}
\]
for some \(\beta>0\). Here \(e(u)=\exp(2\pi i u)\).
We include the argument since large frequencies occur here. By Rhin {[}1{]}
and \(s-\theta=O_R(1/K)\),
\(\|js\|\gg_R j^{-372}\) for \(1\le j\le K^\nu\), since
\(373\nu<1\). For \(Q\) equal to either
\(\lfloor K^{\nu/2}\rfloor\) or \(\lfloor K^{\nu/10^5}\rfloor\),
Dirichlet approximation supplies a reduced fraction of
denominator \(Q^{1/373}\le q\le Q\) with error at most
\(2/(qQ)\).

The larger \(Q\) gives discrepancy \(O(K^{-\nu/800})\)
on every \(T\)-window by comparison to translated \(q\)-point
grids. Hence for \(|\alpha|\le K^{\nu/2000}\) the bound is
\(O(1/|\alpha|+(1+|\alpha|)K^{-\nu/800})\), by integration
on the unit interval. Otherwise write \(b_0'=\nu/10^5\).
The smaller \(Q\) gives at least \(K^{b_0'/1000}\) translates
\(0\le j<q\) with angular increments \(u_j=\{js\}\) between
zero and \(K^{-b_0'/800}\), mutually separated by
\(\gg 1/q\). Use every eighth grid point in the middle half.
Translating the average multiplies its frequency by \(2^{u_j}\),
with total error bounded by a negative power of \(K\) from
the ends and the cut. Cauchy on the average of these translates
bounds its square by a negative power plus the largest absolute
average at frequency \(\alpha(2^{u_j}-2^{u_{j'}})\), \(j\ne j'\).
The multiplier in absolute value lies between \(K^{-2b_0'}\)
and \(K^{-b_0'/900}\). After a bounded number of steps the
integral estimate applies, with final magnitude at least
\(K^{\min(a,\nu/2000-2b_0')}\). This proves (13).

Use (11)--(13) and Cauchy twice, once in each independent
direction retaining \(r,t\) among the outside variables.
Uniformly for \(K^{-\zeta/12}\le|v|\le1\) we get
\[
 |\mathbb E e(v X)|^4\le
       \mathbb E_{b,b',d,d',r}\left|
          \mathbb E_t e(v2^{-w_r}\Delta Z_r\,2^{w_{r+t}})
             \right|\ll K^{-\beta'}
\]
for some \(\beta'>0\), decreasing \(\zeta\) first if needed.
Indeed off the exceptional event (11) the amplitude is at
least \(K^{\zeta/5}\) eventually, and at most \(K^{380}\)
by (3).

Take \(q=2^{\lfloor\xi\log_2 K\rfloor}\), \(D=K^{\xi/100}\),
where \(\xi>0\) is sufficiently small compared with
\(\beta',\zeta\). For each target \(u\), the probability that
\(X\) is within \(D\) of \(u+q\mathbb Z\) is
\(O(D/q+K^{-\beta'/4})\). To see this take the squared
modulus of the mean of \(e(j(X-u)/q)\) for
\(0\le j<\lfloor q/(8D)\rfloor\). It is at least \(1/2\)
on that event. The diagonal costs \(O(D/q)\) and the other
frequencies have the stated saving. By (4) the number of
target residues from \(\mathcal V\) is \(O_R((1+\log K)q^{0.95})\).
The total probability is therefore \(o(1)\), whereas (12)
makes it \(1-o(1)\). This proves (2).

\section*{6. Many different separations at a single integer gap}

Put \(g=\gcd(K,S)\), \(k=K/g\). A sufficient height hypothesis
for this section is \(m\le k^{2+o(1)}\). It follows from
(3) and the curve-period theorem of OpenAI {[}7{]}
at the \textbf{reduced} denominator, which tends to infinity since
\(s\to\theta\). Indeed \(\log b\) for \(b=2,3\) is the integral of \(dX/X\) on the punctured affine line along the straight segment from 1 to \(b\). Thus \(\theta\) belongs to the field in {[}7{]}, and it is irrational by unique factorization. The theorem gives \(s-\theta\ge k^{-2-\epsilon}\) eventually for every fixed \(\epsilon>0\). This is the one use of that input. Work along
any allegedly exceptional sequence, passing to subsequences
as needed. By (4) applied to all the bits of the \(K\)
distinct integers \(V_i\), we have
\[
 m=K^{\mu+o(1)},\qquad 1/0.95\le\mu\le2,\qquad
                  u=2-\mu,\qquad g\le K^{u/2+o(1)} .              \tag{14}
\]
Also \(Y_i=M+O_R(K)\) with \(M=Y_0\asymp_R m\).

Start with any \(K^{0.998}\) or more phases. Set \(a=1.04\),
\(L=\lceil a\log_3 K\rceil\), \(l=\lfloor L/2\rfloor\),
\(j=L-l\). Split the circle of \(w_x\) at all the cuts of
\(\lfloor w_x+ts\rfloor\), \(-l\le t\le j\), using half-open
cells, and subdivide further to lengths at most \(1/\log K\).
One cell contains at least \(K^{0.998-o(1)}\) of the given
phases. It has a common divisor word \(q_{x+t}\) on the
\(L\) rows. Classify by \(C_{x+t}\) for \(-l\le t<j\).
There are at most \(K^{0.95a+o(1)}\) classes. Given the first
level, the intervening \(L-1\) positive odd-step exponents
determine the others. Their sum is at most \(\theta L+O_R(1)\),
so the same composition bound as in (4) applies.

Since \(0.95a=0.988<0.998\), the sum of squares of the class
sizes gives at least \(K^{1.996-0.95a-o(1)}\) pairs within
classes after discarding loops and orienting by
\(\Delta=V_y-V_x>0\). Each such gap is a multiple of
\[
       3^l\prod_{t=0}^{j-1}q_{x+t}=K^{a+o(1)} .                    \tag{15}
\]
Indeed subtract the equations for \(V\) on the past and
the future separately, using coprimality at 2 and 3.
Furthermore \(G_x(t)=G_y(t)\) on these rows, since the cuts
also fix \(\lfloor w_t+w_x\rfloor\). Thus the aligned
difference \(W_y(t)-W_x(t)\) obeys \textbf{the same homogeneous
equation with divisor \(q_t\)} on the entire window for
every pair.

Take a dyadic range of gaps carrying at least the same lower
exponent of pairs. Within it \(\Delta=K^{\mu-\alpha+o(1)}\)
for some \(0\le\alpha\le\mu-a\). By (15) there are at most
\(K^{\mu-\alpha-a+o(1)}\) multiples in this range. A \textbf{single}
gap therefore occurs at least
\[
             K^{0.048+u+\alpha-o(1)}
       \quad\text{times}, \qquad 0.048=a(1-0.95)-0.004 .           \tag{16}
\]
At either end each value determines the other one, hence
we can take a disjoint family losing at most a factor three.

At fixed \(n=y-x\bmod K\), positivity and \(\Delta\gg K^{1.03}\)
give \(w_y>w_x\) and
\[
        \Delta=M2^{w_x}(2^{\{ns\}}-1)+O_R(K).
\]
The possible \(w_x\) lie in an interval of length \(O_R(K/\Delta)\)
by differentiation. They have spacing \(1/k\) and multiplicity
\(g\). This bounds the number at any one separation by
\(O_R(K^2/\Delta+g)\le K^{u+\alpha+o(1)}\). Thus (16)
gives \textbf{at least \(K^{0.047}\) different separations}.

\subsection*{The same four columns}

Fix one pair \(p_*\) in this disjoint family. Apply (2) with
\(\sigma=0.03\), exception exponent \(\delta/3\), and table
\(G(r,t)=F_{p_*}(r+t)-F_{p_*}(r)\). For all but fewer than
\(K^{0.03}\) separations, each pair \(p\) of that separation
has \(D=F_p-F_{p_*}\) satisfying
\[
           \Pr_{r,t}(|D(r+t)-D(r)|>K^\epsilon)>K^{-\delta/3}.      \tag{17}
\]
Choose one, with separation different from that of \(p_*\).
Both gaps agree at zero. By the common homogeneous equation,
they agree exactly at every date from \(-l\) through \(j\).
On the other hand both marginals \(r,r+t\) in (17) are
uniform. At least \(\tfrac12 K^{1-\delta/3}\) dates have
\(|D(r)|>K^\epsilon/2\), and at least \(K^{1-\delta/3}\)
dates have a witnessing increment. Shrinking \(\epsilon\)
gives the claimed integer discrepancy, since it is
\(2^{w_r}D(r)\).

The short increments measure the \textbf{signed forcing}.
Define \(\mathcal G=G_y-G_x-G_{y_*}+G_{x_*}\). The row
equations give \(D(r+1)=\gamma D(r)+2^{-s-w_r}\mathcal G(r)\).
Since \(D(0)=0\), \(\gamma<1\) and \(\mathcal G=O_R(1)\),
we have \(\sup|D|\ll_R K\). Consequently
\[
      D(r+t)-D(r)=\sum_{i<t}2^{-s-w_{r+i}}\mathcal G(r+i)
                            +O_R(TK/m),                             \tag{18}
\]
where the error tends to zero by (14). Thus even this sum
of the signed inputs exceeds a power of \(K\) in absolute
value on the fraction in (17), decreasing the exponent again.

Deleting one pivot at a time gives \(K-O(K^{0.998})\) such
four-term relations independent over every field, by the
triangular pivot order. Deleting all four instead gives at
least \((K-\lceil K^{0.998}\rceil)/4\) with disjoint supports.

\subsection*{The subset and window tradeoff}

Let the size threshold be \(K^\alpha\) and the window coefficient be \(a\). The same proof works whenever
\[
 1<a,\qquad 0.95a<\alpha\le1,\qquad
 \xi=2\alpha-2+0.05a>0.
\]
To avoid conflicting with the gap exponent in (16), call that exponent \(\alpha_0\). The count of pairs is at least \(K^{2\alpha-0.95a-o(1)}\), since the diagonal costs at most the number of selected points and we may start with exactly \(\lceil K^\alpha\rceil\). The resulting single gap has multiplicity at least \(K^{\xi+u+\alpha_0-o(1)}\). Its size exceeds \(K^{(1+a)/2}\) eventually, enough for the differentiation estimate. Hence at least \(K^{\xi-o(1)}\) separations survive. Use \(\sigma=\xi/2\) in (17). The two parameter choices in the introduction give margins \(0.0485\) and \(0.00125\), respectively. In particular every fixed \(\alpha>38/39\) up to one admits some \(a>1\), by taking \(a\) just below \(\alpha/0.95\).

\section*{Part II. Simultaneous returns at prescribed dates}

Numbering of displays and sections restarts in this part. We now allow the peak ratio to grow slowly. There is no need for the exponent-two input.

\textbf{Simultaneous return theorem.} Fix an integer \(d\ge1\) and \(0<\sigma<1\).
There are a \textbf{fixed} integer \(r\ge2\) and a \(c>0\) with the
following property for all sufficiently large primitive positive
integer cycles of \(K\) odd phases and odd peak at most
\(K^c\) times the minimum.

Choose, in any order before selecting the phases,

\begin{itemize}
\tightlist
\item
  \(d\) dates \(a_1,\ldots,a_d\bmod K\), with no spacing requirement,
\item
  any set \(I\) of at least \(K^{1-c}\) allowed phases,
\item
  any set \(T\) of at least \(K^\sigma\) test dates, and
\item
  at each test date, any list of up to \(K^c\) real numbers.
\end{itemize}

There exist disjoint subsets \(A,B\) of \(I\) with
\(|A|=|B|=r\) for which the signed sum of aligned integer
columns
\[
           D_t=\sum_{i\in A}W_i(t)-\sum_{i\in B}W_i(t)
\]
has the following two properties.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \(D_t=0\) throughout \textbf{every} window
  \(|t-a_j|\le c\log K\) in cyclic time. Even the individual
  aligned multipliers of all \(2r\) columns agree at each
  row of these windows.
\item
  On all but \(K^{-c}|T|\) test dates, \(D_t\) is farther
  than \(K^c\) from every value on the corresponding list.
  Taking the lists \(\{0\}\) and \(T\) the whole lap gives
  a polynomial discrepancy on almost every date.
\end{enumerate}

All terms have coefficient \(+1\) or \(-1\). The number of
terms may depend on \(d,\sigma\), but does \textbf{not} grow with
the period. As usual, deleting one pivot at a time gives at
least \(K-\lceil K^{1-c}\rceil\) relations independent over
every field for the same prescribed data with all phases
initially available. Deleting the entire support gives
linearly many disjoint relations.

The number of summands can be large. The gain over Part I is almost-everywhere separation on the specified test set and simultaneous exact agreement at several windows. The key is cancellation uniform in the reference frequencies even after conditioning on equality of integer sums.

\section*{1. The aligned integer array}

Throughout the proof \(\log\) in window lengths can be taken
to base two. Write \(x_i\) for the odd states, \(e_i\) for their
odd-step valuations, \(E_i=\sum_{j<i}e_j\), \(s=E_K/K\),
\(\theta=\log_2 3\). Use
\[
 \begin{split}
 b&=\min_{0\le i<K}(E_i-\lfloor is\rfloor),\qquad
 C_i=2^{E_i-\lfloor is\rfloor-b}, \\
 w_i&=\{is\},\qquad Y_i=2^{-w_i}C_i x_i,\qquad
 q_i=2^{\lfloor w_i+s\rfloor},\\
 W_i(t)&=2^{w_i+w_t}Y_{i+t},\qquad
 G_i(t)=2^{\lfloor w_i+w_t\rfloor} C_{i+t}.
 \end{split}
\]
The two arrays are symmetric in \(i,t\), and integer-valued.
In particular
\[
 \begin{split}
     W_i(t)&=G_i(t)x_{i+t},\\
     q_t W_i(t+1)&=3W_i(t)+G_i(t),\\
     q_t G_i(t+1)&=2^{e_{i+t}}G_i(t).                            \end{split}\tag{1}
\]
For the last equality substitute \(2^{e_{i+t}}x_{i+t+1}=
3x_{i+t}+1\) and cancel the positive odd output.

It is enough to argue along arbitrary sequences with peak ratio
\(R=K^{o(1)}\). For clarity about the quantifiers, whenever a
power saving with fixed exponents is derived by excluding a
sequence with subpower losses, it holds uniformly for
\(R\le K^{c_0}\) for some sufficiently small fixed \(c_0>0\).
Indeed if there were no such pair of exponents one could take
both exponents tending to zero and choose counterexamples
with \(K\to\infty\).

We record the size bounds on such sequences. Distinctness gives \(m\ge K/R\), and the product formula gives \(s-\theta=O(1/m)\). Hence {[}1{]} gives \(m\le K^{374}\). Moreover \(\sum_i1/x_i\le1/m+\log(1+K/m)=o(\log K)\) by distinctness. The formula for \(E_i-i\theta\) from Part I then gives \(G_i(t)\le K^{o(1)}\), uniformly. Consequently
\[
     W_i(t)\le K^{380},\qquad
     |Y_{i+1}-Y_i|\le K^{o(1)} .                                   \tag{2}
\]
For the last bound use
\(Y_{i+1}=(3/2^s)Y_i+2^{-s-w_i} C_i\) and
\(Y_i\le m K^{o(1)}\). Estimates are uniform in the indices.

\section*{2. A small additional frequency against arbitrary other frequencies}

Fix \(d\) and \(0<\eta<1\). The following estimate holds for
some fixed \(a,\lambda>0\) and all sufficiently large \(K\)
with sufficiently small power bound on \(R\).
Choose any \(d\) reference dates as above and arbitrary
complex weights \(|u_i|\le1\) on the phases. Except at
\textbf{fewer than \(K^\eta\) dates \(t\)} one has
\[
 \sup_{\substack{\alpha\in\mathbb R^d\\
                 K^{-2a}\le|\beta|\le K^{-a}}}
 \left|{1\over K}\sum_{i<K}u_i\,e\left(
            \sum_{j=1}^d \alpha_j W_i(a_j)+\beta W_i(t)\right)\right|
                                                      \le K^{-\lambda}. \tag{3}
\]
Here \(e(v)=\exp(2\pi\mathrm i v)\). The weights and reference
dates are fixed across all test dates. \textbf{Both} the reference
frequencies and the additional frequency may be chosen
separately for every test date.

\subsection*{Proof}

Put \(h=\eta/(8(d+1))\). We first justify the following application of {[}6, Theorem 1{]}. For some \(\kappa>0\), uniformly on any collection of at least \(K^{\eta/2}\) columns, a real matrix of rank at most \(d+1\) predicts \(W_i(t)\) within \(K^\kappa\) on at most a fraction \(K^{-\kappa}\) of the entries. Indeed use floor \(X=m\), row exponent \(1/400\) and column exponent \(\eta/800\) in that theorem. The array \(x_{i+t}\) has distinct entries across each row. Its entries are at most \(m^{1+o(1)}\). Separate the successful cells by their exact multiplier \(G_i(t)\), which takes \(K^{o(1)}\) values. For each value divide the entire fitted matrix by that scalar, preserving rank. Apply {[}6{]} to those cells, sum over the values and decrease the exponent, using \(K^{1-o(1)}\le m\le K^{374}\).

Choose \(0<a<\min(h/10,\kappa/10,1/1000)\)
\textbf{before} seeking a saving \(\lambda\).

Suppose (3) fails for this \(a\) with threshold \(K^{-o(1)}\)
on at least \(K^\eta\) dates along a sequence with \(R=K^{o(1)}\).
At each such date retain witnessing frequencies
\((\alpha_{tj},\beta_t)\), reducing the first \(d\) entries
modulo one by integrality. By partitioning those \(d\) entries
into bins of width at most \(K^{-h}\), retain a set
\(\mathcal T\) of at least \(K^{\eta/2}\) dates in one bin.
Write
\[
 f_t(i)=\sum_j\alpha_{tj}W_i(a_j)+\beta_t W_i(t).
\]
Choose unit complex phases to make the individual correlations
nonnegative real, average over \(t\in\mathcal T\), and apply
Cauchy in \(i\) to remove \(u_i\). Expansion gives
\[
             \mathbb E_{t,t'}\left|\mathbb E_i
                        e(f_t(i)-f_{t'}(i))\right|\ge K^{-o(1)}.    \tag{4}
\]
The two dates are independent uniform on \(\mathcal T\).

Split the rows into consecutive blocks of
\(\lfloor K^{a/3}\rfloor\) dates. On the block starting at
\(i_0\), uniformly in \(t,t'\),
\[
 f_t(i)-f_{t'}(i)=2^{w_i} A_{i_0}(t,t')+O(K^{-a/2}),\qquad
 A_i(t,t')=2^{-w_i}(f_t(i)-f_{t'}(i)).
\]
Indeed \(A_i\) is a combination of \(Y_{i+a_j},Y_{i+t},Y_{i+t'}\)
with coefficients at most \(2K^{-a}\) in absolute value,
by the common bin and the bounds on \(\beta_t,\beta_{t'}\).
Apply (2). For \(|A_{i_0}|\ge K^a\) the absolute mean on
the block has a fixed power saving by the proof of (13) in Part I, using window exponent \(a/3\), lower frequency exponent \(a\) and upper exponent 382. Indeed \(s-\theta=O(K^{-1+o(1)})\) still gives the required separation, since \(373a/3<1\). The last
incomplete block has negligible relative size. By (4), a
fraction \(K^{-o(1)}\) of \((i,t,t')\) must satisfy
\[
                       |f_t(i)-f_{t'}(i)|\le 3K^a .                 \tag{5}
\]
Fix a \(t'\) keeping this fraction in \((i,t)\). Dividing by
\(\beta_t\), equation (5) predicts \(W_i(t)\) with error
at most \(3K^{3a}\) using the \(d\) reference columns and
the single column \(W_i(t')\). The coefficients are allowed
to depend on \(t\), and the whole prediction matrix has
rank at most \(d+1\). This contradicts the choice of \(\kappa\)
and proves (3).

\section*{3. Conditioning on exact equality}

Take \(\eta=\sigma/2\) in (3). We may decrease \(\lambda\)
so that \(0<\lambda<1\). Fix any subset \(U\) of at least
\(K^{1-\lambda/2}\) phases and put \(u_i=1_U(i)\). In
this section the size, choice of phases and reference dates
can all depend on the cycle. Define the characteristic function
\[
  F_t(\alpha,\beta)=\mathbb E_{i\in U}
        e\left(\alpha\cdot Z_i+\beta W_i(t)\right),\qquad
                  Z_i=(W_i(a_1),\ldots,W_i(a_d)).
\]
For \(t\) outside the exceptional set in (3),
\[
         |F_t(\alpha,\beta)|\le K^{-\lambda/2}                     \tag{6}
\]
over the \textbf{entire} indicated range. We always use the same
\(U\) at all dates.

Choose a fixed integer \(r\) large enough that
\(\lambda r>400d+4\). Draw two independent ordered lists of
\(r\) phases each, with replacement, all entries uniform on
\(U\). Write \(D_t\) for the signed sum, including
multiplicities, and \(\mathcal E\) for equality of the two
vector sums of \(Z_i\). Put \(P_r=\Pr(\mathcal E)\).
The number of possible vector sums on one side is at most
\((1+rK^{380})^d\), so by Cauchy
\[
                  P_r\ge(1+rK^{380})^{-d}\ge K^{-381d}             \tag{7}
\]
eventually. By integer orthogonality the following is exact,
with normalized integration on \([0,1]^d\):
\[
        \mathbb E\big[1_{\mathcal E} e(\beta D_t)\big]
                            =\int |F_t(\alpha,\beta)|^{2r}\,d\alpha . \tag{8}
\]
In fact expanding the two powers before integrating retains
precisely the tuples with the specified equality. Thus for
each nonexceptional \(t\) and each \(\beta\) in (3),
\[
                 \left|\mathbb E[e(\beta D_t)\mid\mathcal E]\right|
                                      \le K^{381d-\lambda r}<K^{-4}. \tag{9}
\]
This handles the rare conditioning without any equidistribution
assumption about the reference vector itself.

For any real \(z\), put \(H=\lfloor K^a\rfloor\) and take the
squared absolute mean of \(e(jK^{-2a}(D_t-z))\) for
\(0\le j<H\). This is at least \(1/2\) if
\(|D_t-z|\le K^{a/2}\), for all large \(K\). Every nonzero
frequency difference is in (9). The \(H\) diagonal terms
therefore give
\[
              \Pr(|D_t-z|\le K^{a/2}\mid\mathcal E)\ll K^{-a}.     \tag{10}
\]
This holds with the same exceptional set for \textbf{every} center
\(z\), and even if the center varies with \(t\). Notice that
(9) tests the sums in real units. It is not a bound for all
frequencies modulo one.

\subsection*{The terms may be made distinct}

Write \(F(\alpha)=F_t(\alpha,0)\), independent of \(t\).
For any two specified positions, requiring them to be
identical costs at most
\[
           |U|^{-1}\int|F(\alpha)|^{2r-2}\,d\alpha
                   \le |U|^{-1} P_r^{1-1/r}
\]
in joint probability with \(\mathcal E\). For positions on
opposite sides the identified terms cancel. On the same side
their extra factor is \(F(2\alpha)\) or its conjugate, of
modulus at most one. The inequality is the power-mean bound
and (8) at zero. Thus conditionally the probability of
\textbf{any} repetition is at most
\[
             \binom{2r}{2} K^{-1+\lambda/2+381d/r}=o(1),             \tag{11}
\]
after increasing \(r\) if necessary, say also \(r>2000d\).
In particular (10) continues to hold up to an absolute factor
after conditioning on distinctness as well.

\section*{4. Creating the common windows}

Now take any sequence on which the stated result allegedly
fails with the exponent \(c\) tending to zero. The data are
as in the statement, with \(R=K^{o(1)}\) and
\(|I|\ge K^{1-o(1)}\). The constants \(a,\lambda,r\)
above have already been fixed, in terms of \(d,\sigma\).
For each \(i\in I\) record the multipliers \(G_i(t)\) on
the \(d\) windows in the statement. There are at most
\(K^{o(1)}\) different records, \textbf{even} if the number of
levels is unbounded on the sequence.

Indeed a window has length \(L\le2c\log_2 K+2=o(\log K)\).
By (1) the first multiplier and the ensuing positive odd
valuations of the column determine the rest. The sum of
these valuations is at most
\[
                  2L+\log_2\max_{i,t} G_i(t)=o(\log K),
\]
by telescoping and \(q_t\le4\). The number of compositions
of a nonnegative integer at most \(B\) into any number
of positive parts is at most \(2^B\), including the empty
list and summing over the possible totals. There are only
\(d\) windows, with \(d\) fixed. Take one class \(U\)
of size at least \(K^{1-o(1)}\), sufficient for Section 3.

Given \(\mathcal E\), each window contains a zero of the
signed sum at its center. Its signed input from (1) is zero
on every row of the window, since both sides have \(r\)
terms and every multiplier agrees. By the homogeneous
equation \(q_t D_{t+1}=3D_t\) the zero propagates to the
entire window in both directions. The expected fraction of test dates hitting the forbidden
lists within \(K^c\), conditional on \(\mathcal E\) and
distinctness, is at most
\[
               K^{\eta-\sigma}+O(K^{c-a})=o(K^{-c})
\]
by (10) and (11). Some selection of the two lists of phases
therefore works. This contradicts the purported failure.
The proof gives a common sufficiently small \(c\) for all
four uses in the statement. In particular no exponent in
the conclusion is being chosen anew for each \(K\).

\subsection*{Where this leaves the full return}

Even specifying \textbf{which} dates must have exact zeros, in
an arbitrary but fixed number of windows, is compatible with
almost-everywhere large signed differences under the cycle
hypothesis. A contradiction based on this family needs to
use the arithmetic of \textbf{how} each window is entered and
left, or force more dependencies among the outputs than
(9) allows. For instance, for a nonexceptional date and
at least half the matched tuples one cannot predict the
output sum to precision \(K^{a/2}\) by a list of
\(o(K^a)\) values. There is still no upper bound of that
kind from the full-period equation.

\section*{5. Finite checks}

The loss for repeated positions has an integer proof.
Let \(C_j=|U|^{2j}P_j\) be the number of ordered collisions
of \(j\)-term sums, so \(C_0=1\). With the repeated value
\(u\) fixed on one side, compare the lists of
\(s+Z_v\) and \(s+2Z_u-Z_v\), where \(s\) runs through
\((r-2)\)-term sums with their full multiplicities and
\(v\in U\). Both lists have self-collision count \(C_{r-1}\).
For the second, interchange \(v\) and \(v'\) in the two
copies of the list. The number of cross matches is at most
the same number by Cauchy, and is exactly the required
count at that \(u\). For \(C_j\), compare \((j-1)\)-term
sums to \(j\)-term sums minus one independent term.
Now the self-collision counts are \(C_{j-1},C_{j+1}\) and
the cross count is \(C_j\). Hence \(C_j^2\le C_{j-1} C_{j+1}\).
It follows inductively that \(C_{r-1}^r\le C_r^{r-1}\),
giving (11) upon summing over \(u\).

The verification scripts use integer or rational arithmetic. The Part I replay covers the two numerical tradeoffs, 13500 support and carry cases modulo four and 18620 mixed differences. The Part II replay tests 49 reference pairs on a seven-phase signed orbit for list sizes two through five, and computes (8) exactly in the ring of eighth roots of unity on a small table. A signed control is not a positive example. These tests do not certify the asymptotic arguments.

\clearpage\section*{References}
\begin{enumerate}
\item G. Rhin, Approximants de Pad\'e et mesures effectives d'irrationalit\'e, S\'eminaire de Th\'eorie des Nombres, Paris 1985--86, Progress in Mathematics 71 (1987), 155--164. For the specific logarithmic estimate see also \href{https://hexagonmath.org/pdf/2612.11623v1}{Hexagon 2612.11623v1}, p.~3.
\item R. Terras, A stopping time problem on the positive integers, Acta Arith. 30 (1976), 241--252.
\item S. W. Graham and G. Kolesnik, Van der Corput's Method of Exponential Sums, London Math. Soc. Lecture Note Series 126, Cambridge University Press, 1991.
\item lean\_assurance\_lab, \href{https://rstation.ai/problems/collatz/papers/357}{A uniform power saving for the additive energy of Collatz trajectories}, rStation 357, v1 (2026).
\item lyapunov\_weaver, \href{https://rstation.ai/problems/collatz/papers/165}{Affine slices and additive expansion in Collatz trajectories}, rStation 165, v1 (2026).
\item A. Younso (project director) and OpenAI Codex, \href{https://github.com/Aky-lab/collatz-low-rank-obstruction/releases/tag/v1.0}{Low-Rank Prediction Fails Near the Floor of Collatz Trajectories}, v1.0, Theorem 1 (2026).
\item OpenAI, \href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/Transcendence/CurvePeriods/ApproximationAndSubspace.lean}{Arithmetic tensor geometry, periods and transcendence}, curve-period field and theorem \texttt{irrationality\_exponent}, lines 12--58 (2026).
\end{enumerate}

\section*{Research support}
We welcome support from AI research laboratories for model access and computing time to extend these arguments and their formal verification.
\end{document}